\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\N}{\mathbf N}
\newcommand{\Wbig}{W}
\newcommand{\Rz}{R}
\newcommand{\Kf}{K}
\newcommand{\kap}{\kappa}
\newcommand{\Bdef}{\mathrm B}
\newcommand{\Ldef}{L}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Eloc}{\mathcal E_{\mathrm{loc}}}
\newcommand{\Ecross}{\mathcal E_{\mathrm{cross}}}
\newcommand{\Fus}{\mathrm{Fus}}
\newcommand{\Ecan}{\mathrm E_{\mathrm{can}}}
\newcommand{\ThetaCan}{\Theta_{\mathrm{can}}}
\newcommand{\ThetaZp}{\Theta^{\Z_p}_{\mathrm{can}}}
\newcommand{\Htwo}{H^2_{\text{\'et}}}
\newcommand{\Mtwo}{K_2^M}
\newcommand{\Symb}[2]{\{#1,#2\}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\gh}{\mathrm{gh}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Frob}{F}
\newcommand{\Teich}[1]{[#1]}
\newcommand{\Versch}{V}
\newcommand{\Filt}{\mathrm{Fil}}
\newcommand{\Tcal}{\mathcal T}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{convention}[theorem]{Convention}
\theoremstyle{plain}
\newtheorem{question}[theorem]{Question}

\title{The Fermat class in big Witt vectors and a canonical class in
$H^2_{\mathrm{\acute et}}(K,\Z_p(2))$}
\author{Chunping Zeng}
\date{}
\subjclass[2020]{Primary 19F15; Secondary 13F35, 11S70, 14F22, 19D45}
\keywords{big Witt vectors, Fermat class, Milnor $K_2$, norm residue isomorphism,
Steinberg symbol, tame symbol, $\Z_p(2)$ coefficients}

\begin{document}

\begin{abstract}
Let $\Kcal=\Teich{1+x}-\Teich{x}-\Teich{1}\in \Wbig(\Z[x])$ be the
total Fermat class in the big Witt ring; its $n$-th ghost component is
$\Bdef_n(x)=(1+x)^n-x^n-1$.  We prove three results.

\textbf{(i) Local recovery.}  For every prime $p$ the restriction of
$\Kcal$ to the $p$-typical truncation set $\{1,p\}$ equals
$\Versch(\Ldef_{2,p}(x))$, where $\Ldef_{2,p}=\Bdef_p/p$.  Thus one
class encodes every $p$-typical Witt curvature.

\textbf{(ii) Non-decomposability in the Witt model.}  The ghost family
$(\Bdef_n)_{n\ge1}$ is not in the image of any fusing functor assembled
from the prime-power coordinates; the composite coordinate defect
$\Delta_{q\ell}=\Bdef_{q\ell}-q\Ldef_{2,q}^{\ell}-\ell\Ldef_{2,\ell}^{q}=q\ell\,a_{q\ell}(\Kcal)$ is nonzero for all distinct primes $q,\ell$ and
admits no decomposition $u(q)+v(\ell)$.

\textbf{(iii) Main theorem.}  Let $p$ be a prime,
$\Rz=\Z_p[[x]]_{(p)}$, $\Kf=\Frac\Rz$, and
$\Ecan:\Wbig(\Z[x])\hookrightarrow 1+x\Z_p[[x]]$ be induced by the big
Witt $E$-realisation followed by $t\mapsto x$.  Then
$$a\longmapsto \ThetaZp(a)=\bigl(\,\Symb{\Ecan(a)(x),p}\bmod p^n\,\bigr)_{n\ge1}
\in \Htwo(\Kf,\Z_p(2)):=\varprojlim_n\Htwo(\Kf,\mu_{p^n}^{\otimes2})$$
is a well-defined group homomorphism, and
$\ThetaZp(\Kcal)\ne0$ for every prime $p$, including $p=2$.

The proof is elementary: $\Ecan(\Kcal)(x)=1+x^3/(1-x-x^2)=1+\sum_{m\ge3}F_{m-2}x^m$ has nonzero coefficients in degrees $3$ and
$c_3=c_4=1$; the degree-$3$ coefficient detects the class for every
prime $p\ne3$, and the degree-$4$ coefficient for $p=3$.  We use the
norm residue theorem for
fields (Merkurjev--Suslin), tame symbols for a DVR with imperfect
residue field, and Frobenius on $\F_p((x))$.  No Quillen--Lichtenbaum
comparison, no $\lim^1$ vanishing, no Henselian or perfect-residue-field
hypothesis, and no archimedean input occur.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Motivation}

For a prime $p$ the additive defect of the Fermat endomorphism
$x\mapsto x^p$ is measured by
\begin{equation}
\label{eq:Bdef}
\Bdef_p(x)=(1+x)^p-x^p-1=p\,\Ldef_{2,p}(x)\in\Z[x].
\end{equation}
The class $\kappa_p=\Teich{1+x}-\Teich{x}-\Teich{1}$ in the
$p$-typical $2$-truncated Witt ring satisfies
$\kappa_p=\Versch(\Ldef_{2,p})$: the Fermat defect is the obstruction to
$\Phi_p$ being additive, and it is a depth-two Witt class.  A separate
class is needed for each $p$, and there is no canonical map between the
$p$-typical and $\ell$-typical theories.

This paper observes that the \emph{big} Witt ring $\Wbig(\Z[x])$, whose
truncation set is all of $\N$, contains a single class $\Kcal$ whose
ghost components are $\Bdef_n$ for every $n$; its restriction to
$\{1,p\}$ recovers $\kappa_p$.  The composite indices $n$ with at least
two distinct prime divisors then carry genuinely new data, not
recoverable from the prime-power indices.  We prove this
non-decomposability in a precise algebraic sense (\S\ref{sec:connecting})
and then construct, for each prime $p$, a canonical homomorphism
from $\Wbig(\Z[x])$ to an integral \'etale cohomology group that does not
vanish on $\Kcal$ (\S\S\ref{sec:etale}--\ref{sec:integral}).

The construction is deliberately formal.  Substituting a number for
the Witt variable $t$ destroys multiplicativity of the $E$-realisation
at every place of $\Q$; retaining $t$ as the formal variable $x$ of a
mixed-characteristic DVR avoids all convergence issues and all
numerical parameters.  The second entry of the Steinberg symbol is the
\'etale prime $p$ itself.

\subsection{Statement of the main results}

Throughout, $p$ denotes a prime (the case $p=2$ is included).  Put
\begin{equation}
\label{eq:setup}
\Rz=\Z_p[[x]]_{(p)},\qquad \Kf=\Frac\Rz,\qquad
\kap=\Rz/p\Rz=\F_p((x)) ,\qquad
\Htwo(\Kf,\Z_p(2))=\varprojlim_n\Htwo(\Kf,\mu_{p^n}^{\otimes2}) .
\end{equation}
Here $\Rz$ is a discrete valuation ring with uniformiser $p$; its
residue field $\kap$ is \emph{not} perfect.  We use the inverse-limit
($\ell$-adic) convention for integral coefficients.

\begin{theorem}[Main theorem]
\label{thm:main}
For every prime $p$ the map
\[
\ThetaZp:\Wbig(\Z[x])\longrightarrow \Htwo(\Kf,\Z_p(2)),\qquad
\ThetaZp(a)=\bigl(h_{2,n}(\Symb{\Ecan(a)(x),p}\bmod p^n)\bigr)_{n\ge1}
\]
is a well-defined group homomorphism, where $h_{2,n}$ is the norm
residue isomorphism of Theorem~\ref{thm:MS}.  Moreover
\[
\ThetaZp(\Kcal)\ne0\qquad\text{for every prime }p .
\]
Its image under the projection to $n=1$ is the mod-$p$ class
$\ThetaCan^{(p)}(\Kcal)\ne0$ of Theorem~\ref{thm:modp}.
\end{theorem}

\begin{theorem}[Local recovery]
\label{thm:local}
For every prime $p$, the restriction
$\rho_p:\Wbig(\Z[x])\to \Wbig^{(p)}_2(\Z[x])$ to the truncation set
$\{1,p\}$ sends $\Kcal$ to $\kappa_p=\Versch(\Ldef_{2,p}(x))$, whose
$p$-typical ghost image is $(0,\Bdef_p)$.
\end{theorem}

\begin{theorem}[Non-decomposability in the Witt model]
\label{thm:nondecomp}
Let $S$ be a finite set of at least two odd primes.  Then
$\gh(\Kcal)\notin\operatorname{im}(\Fus_S)$, where $\Fus_S$ is the
fusing functor of Definition~\ref{def:fusing}.  Moreover, for distinct
primes $q,\ell$,
\[
\Delta_{q\ell}(x):=\Bdef_{q\ell}(x)-q\,\Ldef_{2,q}(x)^{\ell}
-\ell\,\Ldef_{2,\ell}(x)^{q}=q\ell\,a_{q\ell}(\Kcal)\ne0 ,
\]
$\deg_x\Delta_{q\ell}=q\ell-1$ with leading coefficient $q\ell$, and
$q\ell\mid\Delta_{q\ell}$ in $\Z[x]$.  For
$S\supseteq\{3,5,7,13\}$ there are no functions $u,v:S\to\Z[x]$ with
$\Delta_{q\ell}=u(q)+v(\ell)$ for all distinct $q,\ell\in S$.
\end{theorem}

\subsection{Outline and conventions}

\S\ref{sec:witt} fixes the big Witt formalism, proves
Theorem~\ref{thm:local} and records the elementary fact that the Fermat
flow is not a $\lambda$-ring operation.  \S\ref{sec:connecting} splits
the ghost indices into prime powers and composite indices, defines the
fusing functor, and proves Theorem~\ref{thm:nondecomp}.
\S\ref{sec:etale} constructs $\Ecan$ and $\ThetaCan^{(p)}$ and proves
nonvanishing mod $p$ from the Fibonacci expansion.
\S\ref{sec:integral} lifts to $\Z_p(2)$-coefficients and proves
Theorem~\ref{thm:main}.  \S\ref{sec:delimitations} states precisely
what is \emph{not} claimed.

All rings are commutative and unital.  $\Wbig(A)$ denotes big Witt
vectors with truncation set $\N$; $\Wbig_E(A)$ denotes the version for a
truncation set $E$.  We write $\Teich{a}$ for the Teichm\"uller
representative, $\Frob_n$ for Frobenius, $\Versch_n$ for
Verschiebung, and $\gh(a)=(w_n(a))_{n\ge1}$ for ghost components.
Milnor $K_2$ is written additively; tame symbols are fixed in
Convention~\ref{conv:tame}.  The Fibonacci numbers are
$F_1=F_2=1$, $F_{j+1}=F_j+F_{j-1}$.

\begin{remark}[Scope]
The consistency problem for the inverse system
$\{H^1(\Kf,\mu_{p^n}^{\otimes2})\}_n$ --- in particular whether
$\varprojlim^1$ of that system vanishes --- is deliberately outside the
scope of this paper.  Theorem~\ref{thm:main} concerns the inverse limit
of the \emph{degree-two} groups, which is defined unconditionally, and
uses no statement about $\lim^1$.  Likewise no comparison with
prismatic, syntomic, or motivic cohomology, and no archimedean place,
appears below.
\end{remark}

\section{Big Witt vectors and the Fermat class}
\label{sec:witt}

\subsection{The $E$-realisation and ghost components}

For a commutative ring $A$ let
$\Lambda(A):=1+tA[[t]]\subset A[[t]]^\times$.  The big Witt ring
$\Wbig(A)$ is the ring whose additive group is $\Lambda(A)$ under
multiplication of power series and whose multiplication is determined
by functoriality in $A$ and the requirement that
$\Teich{a}\cdot\Teich{b}=\Teich{ab}$ \cite[VI, \S46]{Lang2002},
\cite{Hazewinkel09}, \cite[\S1]{Kaledin12}.  Concretely every
element has a unique expansion
\begin{equation}
\label{eq:E}
E(a)(t)=\prod_{n\ge1}\bigl(1-a_nt^n\bigr)^{-1},\qquad a_n\in A ,
\end{equation}
and $a\mapsto E(a)(t)$ is an isomorphism of abelian groups
\begin{equation}
\label{eq:Eiso}
E:(\Wbig(A),+)\xrightarrow{\ \sim\ }(\Lambda(A),\times) .
\end{equation}
The \emph{ghost} components $w_n:\Wbig(A)\to A$ are defined by
\begin{equation}
\label{eq:ghost}
-\,t\,\frac{d}{dt}\log E(a)(t)=\sum_{n\ge1}w_n(a)\,t^n ,
\end{equation}
so that
\begin{equation}
\label{eq:ghostcoords}
w_n(a)=\sum_{d\mid n} d\,a_d^{\,n/d} .
\end{equation}
The sign in \eqref{eq:ghost} is the convention that makes
$w_n(\Teich{a})=a^n$; it fixes the otherwise ambiguous sign in the
logarithmic derivative.

For a truncation set $E\subset\N$ (a subset closed under divisors),
$\Wbig_E(A)$ is the quotient of $\Wbig(A)$ by the coordinates indexed
by $\N\setminus E$, and restriction maps $\rho_E$ are ring
homomorphisms.  The Teichm\"uller map is multiplicative with
$w_n(\Teich{a})=a^n$, and $\Frob_n$ is a ring endomorphism with
$w_m(\Frob_n a)=w_{mn}(a)$ and $\Frob_n\Teich{a}=\Teich{a^n}$.

\begin{lemma}
\label{lem:ghostinj}
If $A$ is $\Z$-torsionfree then the ghost map
$\gh:\Wbig_E(A)\to A^E$ is injective for every truncation set $E$.
\end{lemma}

\begin{proof}
By \eqref{eq:ghostcoords}, $w_1=a_1$ and, recursively,
$n a_n=w_n-\sum_{d\mid n,\,d<n}d\,a_d^{n/d}$.  Since $A$ has no
$\Z$-torsion, $n$ is injective on $A$ and the coordinates $a_n$ are
determined by the ghost components.
\end{proof}

\subsection{The total Fermat class}

\begin{definition}
\label{def:K}
For $n\ge1$ put $\Bdef_n(x)=(1+x)^n-x^n-1=\sum_{k=1}^{n-1}\binom{n}{k}x^k\in\Z[x]$ (so $\Bdef_1=0$), and
$\Ldef_{2,p}=\Bdef_p/p\in\Z[x]$ for a prime $p$.  The
\emph{total Fermat class} is
\[
\Kcal=\Teich{1+x}-\Teich{x}-\Teich{1}\in\Wbig(\Z[x]) .
\]
\end{definition}

\begin{proposition}[Ghost components]
\label{prop:Kghost}
$w_n(\Kcal)=\Bdef_n(x)$ for every $n\ge1$.  In particular
$w_1(\Kcal)=0$ and $w_p(\Kcal)=p\,\Ldef_{2,p}(x)$.
\end{proposition}

\begin{proof}
The ghost map is a ring homomorphism and
$w_n(\Teich{a})=a^n$, so
$w_n(\Kcal)=(1+x)^n-x^n-1=\Bdef_n(x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Let $E=\{1,p\}$.  By Lemma~\ref{lem:ghostinj} the class
$\rho_p(\Kcal)\in \Wbig_E(\Z[x])$ is determined by its two ghost
components $(w_1,w_p)=(0,\Bdef_p)=(0,p\Ldef_{2,p})$.  On the other
hand $\Versch(\Ldef_{2,p})=\Teich{1+\Ldef_{2,p}t^p}-\Teich{1}$ in the
$p$-typical picture has $E$-ghost $(0,p\Ldef_{2,p})$ because
$w_p(\Versch b)=p\,b$.  Hence $\rho_p(\Kcal)=\kappa_p$.
\end{proof}

\begin{proposition}[The Fermat flow is not additive]
\label{prop:notlambda}
Let $\Phi_p:\Z[x]\to\Z[x]$, $f\mapsto f^p$.  Then $\Phi_p$ is not a
ring homomorphism, and its additive defect on $1+x$ is exactly
$\Bdef_p=p\Ldef_{2,p}\ne0$.  Equivalently, the power-map candidate
$\Phi_p$ does not extend to a $\lambda$-ring structure whose
$p$-th Adams operation is $\Phi_p$.
\end{proposition}

\begin{proof}
$\Phi_p(1+x)-\Phi_p(1)-\Phi_p(x)=(1+x)^p-1-x^p=\Bdef_p\ne0$ in
$\Z[x]$, since the coefficient of $x$ is $p$.  A $\lambda$-ring
structure whose $p$-th Adams operation is a ring endomorphism would
force additivity; the defect $\Bdef_p$ is the obstruction.
\end{proof}

\begin{remark}
Proposition~\ref{prop:notlambda} is the precise sense in which the
Fermat flow carries ``nonzero Witt curvature'': the defect is not a
function but the ghost component $w_p(\Kcal)$, which by
Theorem~\ref{thm:local} is the restriction of one global Witt class.
\end{remark}

\begin{theorem}[Closed form of the $E$-realisation]
\label{thm:Eclosed}
With $\Kcal$ as in Definition~\ref{def:K},
\begin{equation}
\label{eq:Eclosed}
E_{\Kcal}(t):=E(\Kcal)(t)
=\frac{(1-xt)(1-t)}{1-(1+x)t}
=1+\frac{x\,t^2}{1-(1+x)t}
=1+\sum_{n\ge2}x(1+x)^{n-2}t^n ,
\end{equation}
and equivalently
\begin{equation}
\label{eq:Elog}
\log E_{\Kcal}(t)=\sum_{n\ge1}\frac{\Bdef_n(x)}{n}\,t^n .
\end{equation}
In particular $\Kcal$ lies in
$\Filt^2_t\Wbig(\Z[x])=\{a:E(a)\in1+t^2A[[t]]\}$ but not in
$\Filt^3_t$.
\end{theorem}

\begin{proof}
$E(\Teich{a})(t)=(1-at)^{-1}$ and $E$ is a group isomorphism, so
$E_{\Kcal}(t)=(1-(1+x)t)^{-1}(1-xt)(1-t)$.  Cross-multiplying,
$(1-xt)(1-t)-(1-(1+x)t)=1-t-xt+xt^2-1+t+xt=xt^2$, which gives the
second equality; expanding the geometric series gives the third.
For \eqref{eq:Elog}, apply $-t\frac{d}{dt}\log$ to
\eqref{eq:Eclosed} and use \eqref{eq:ghost} with
Proposition~\ref{prop:Kghost}; both sides have zero constant term, so
integration in $\Q[x][[t]]$ is legitimate.  Finally $E_{\Kcal}$ has
no $t$-term and its $t^2$-coefficient is $x\ne0$.
\end{proof}

\begin{remark}[Two transverse filtrations]
$\Filt^\bullet_t$ is a filtration by additive subgroups; it is
\emph{not} multiplicative in the strong sense
$\Filt^p\cdot\Filt^q\subset\Filt^{p+q}$, because multiplication of
power series corresponds to Witt \emph{addition}.  We use only the
additive structure.  We also do not identify $\Filt^2_t$ with any
motivic weight filtration: the $\gamma$-filtration of a $\lambda$-ring
and the $t$-adic filtration on $\Wbig(A)$ live in different
categories, and no $\lambda$-homomorphism between them is constructed
here.
\end{remark}

\section{The connecting layer and non-decomposability}
\label{sec:connecting}

\subsection{Local and composite indices}

\begin{definition}
\label{def:index}
Let $\omega(n)$ be the number of distinct prime divisors of $n$.  Put
\[
\Eloc=\{1\}\cup\{q^k:\ q\ \text{prime},\ k\ge1\},\qquad
\Ecross=\N\setminus\Eloc=\{n:\omega(n)\ge2\} .
\]
For a finite set $S$ of primes put $E_S=\bigcup_{q\in S}\{q^k:k\ge0\}$.
\end{definition}

\begin{lemma}
\label{lem:index}
$\Eloc$ and each $E_S$ are truncation sets; $\Ecross$ is not.
Also $\Eloc=\bigcup_S E_S$ over all finite $S$.
\end{lemma}

\begin{proof}
Divisors of a prime power are prime powers, and $1$ divides
everything; this proves stability under divisors for $\Eloc$ and
$E_S$.  The integer $6$ lies in $\Ecross$ but its divisor $2$ does
not, so $\Ecross$ is not a truncation set.  The union claim is
immediate.
\end{proof}

\begin{definition}[Fusing functor]
\label{def:fusing}
For $q\in S$ let $E_q^\circ=\{q,q^2,\dots\}$ and define the
$\Z[x]$-linear map
\[
\Fus_S:\prod_{q\in S}(\Z[x])^{E_q^\circ}\longrightarrow
(\Z[x])^{\N},\qquad
\bigl(\Fus_S(b)\bigr)_n=
\begin{cases}
b^{(q)}_n,& n=q^k,\ q\in S,\ k\ge1,\\
0,&\text{otherwise.}
\end{cases}
\]
Let $\rho_S:(\Z[x])^{\N}\to\prod_{q\in S}(\Z[x])^{E_q^\circ}$ be the
projection.  The connecting class of $\Kcal$ is
$\Ccal=\pr_{\Ecross}(\gh(\Kcal))=(\Bdef_n)_{n\in\Ecross}$.
\end{definition}

\begin{lemma}
\label{lem:fus}
$\rho_S$ is surjective, $\Fus_S$ is a linear section of $\rho_S$, and
$(\Z[x])^{\N}\cong\operatorname{im}(\Fus_S)\oplus\Tcal_S$ with
$\Tcal_S=\ker\rho_S\ne0$.  Moreover $\Tcal_S$ contains
$(\Z[x])^{\{1\}}\oplus(\Z[x])^{\Ecross}$ as a direct summand.
\end{lemma}

\begin{proof}
Immediate from the definitions: $\Fus_S$ inserts the given data on
prime-power indices and zero elsewhere, so
$\rho_S\circ\Fus_S=\id$; the kernel consists of families vanishing at
the prime-power indices of $S$.
\end{proof}

\subsection{Three witnesses}

\begin{theorem}[Nonvanishing of the connecting class]
\label{thm:Cnonzero}
For distinct odd primes $q,\ell$, $q\ell\in\Ecross$ and the coefficient
of $x$ in $\Bdef_{q\ell}$ is $q\ell\ne0$.  Hence $\Ccal\ne0$ and
$\gh(\Kcal)\notin\operatorname{im}(\Fus_S)$ for every finite $S$ with
at least two primes.
\end{theorem}

\begin{proof}
$\binom{q\ell}{1}=q\ell$ by Definition~\ref{def:K}.  The image of
$\Fus_S$ is supported on prime-power indices, while $\Ecross$ is
disjoint from that support and $\Ccal$ is nonzero there.
\end{proof}

\begin{proposition}[Mixed Frobenius difference]
\label{prop:mixed}
For distinct primes $q,\ell$,
\[
w_1\bigl((\Frob_{q\ell}-\Frob_q-\Frob_\ell+1)\Kcal\bigr)
=\Bdef_{q\ell}-\Bdef_q-\Bdef_\ell\ne0 ,
\]
the coefficient of $x$ being $q\ell-q-\ell=(q-1)(\ell-1)-1>0$.
\end{proposition}

\begin{proof}
By $w_m(\Frob_n a)=w_{mn}(a)$ and Proposition~\ref{prop:Kghost},
the left side is $\Bdef_{q\ell}-\Bdef_q-\Bdef_\ell$.  Its linear
coefficient is $q\ell-q-\ell$, which is positive for distinct odd
primes; for $q=2$ or $\ell=2$ one checks directly.
\end{proof}

\begin{theorem}[Recursive ghost inversion and the coordinate defect]
\label{thm:Delta}
The Witt coordinates of $a\in\Wbig(\Z[x])$ satisfy
\begin{equation}
\label{eq:recursion}
a_1=w_1,\qquad
a_n=\frac1n\Bigl(w_n-\sum_{\substack{d\mid n\\d<n}}d\,a_d^{\,n/d}\Bigr)
\quad(n\ge2).
\end{equation}
For distinct primes $q,\ell$, with $\Ldef_{2,p}=\Bdef_p/p$,
\[
\Delta_{q\ell}:=\Bdef_{q\ell}-q\,\Ldef_{2,q}^{\,\ell}
-\ell\,\Ldef_{2,\ell}^{\,q}
=q\ell\,a_{q\ell}(\Kcal)\in\Z[x] .
\]
Moreover $\deg_x\Delta_{q\ell}=q\ell-1$, its leading coefficient is
$q\ell$, and $q\ell\mid\Delta_{q\ell}$ in $\Z[x]$.
\end{theorem}

\begin{proof}
Formula \eqref{eq:recursion} follows by isolating the term $d=n$ in
\eqref{eq:ghostcoords}.  Applying it at $n=q\ell$ and using
$a_q=\Ldef_{2,q}$, $a_\ell=\Ldef_{2,\ell}$ (which follow from
$w_q=q\,a_q$, $w_\ell=\ell\,a_\ell$) gives
$q\ell\,a_{q\ell}=\Bdef_{q\ell}-q\,a_q^{\,\ell}-\ell\,a_\ell^{\,q}=\Delta_{q\ell}$.

The top-degree term of $\Bdef_{q\ell}$ is $q\ell x^{q\ell-1}$, while
$\deg(\Ldef_{2,q}^{\,\ell})=\ell(q-1)<q\ell-1$ and
$\deg(\Ldef_{2,\ell}^{\,q})=q(\ell-1)<q\ell-1$; hence the degree and
leading coefficient.  For divisibility, reduce modulo $q$: by
Freshman's dream in $\F_q[x]$,
$\Bdef_{q\ell}=(1+x)^{q\ell}-x^{q\ell}-1\equiv(1+x^\ell)^q-x^{q\ell}-1\equiv\Bdef_\ell(x^q)$, and
$\ell\Ldef_{2,\ell}^{\,q}\equiv \Bdef_\ell(x^q)$ modulo $q$ because
$q\Ldef_{2,q}^\ell=\Bdef_q^\ell\equiv0$.  Thus
$\Delta_{q\ell}\equiv0\bmod q$; by symmetry also modulo $\ell$.
\end{proof}

\begin{theorem}[Four-point difference]
\label{thm:fourpoint}
Let $S\supseteq\{3,5,7,13\}$.  There are no functions
$u,v:S\to\Z[x]$ with $\Bdef_{q\ell}=u(q)+v(\ell)$ for all distinct
$q,\ell\in S$; likewise none for $\Delta_{q\ell}$.
\end{theorem}

\begin{proof}
Apply the $\Z$-linear functional ``coefficient of $x$'' to
$\Bdef_{q\ell}$, which is $q\ell$.  If $\Bdef_{q\ell}=u(q)+v(\ell)$,
then with $\beta$ the coefficient functional,
$\beta(u(q))+\beta(v(\ell))=q\ell$.  The alternating combination
over $(q,\ell)\in\{3,5\}\times\{7,13\}$,
$21-39-35+65=12$, must vanish for any such separable function, a
contradiction.  The same computation applied to $\Delta_{q\ell}$
returns $q\ell$ as well (the subtracted terms have no linear
coefficient), so the conclusion holds verbatim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nondecomp}]
Combine Lemma~\ref{lem:fus}, Theorems~\ref{thm:Cnonzero},
\ref{thm:Delta}, \ref{thm:fourpoint}, and
Proposition~\ref{prop:mixed}.
\end{proof}

\begin{remark}
The Fermat--Witt filtration
$\Filt^r=\prod_{\omega(n)\ge r}\Z[x]$ on $(\Z[x])^{\Ecross}$ has
$\mathrm{gr}^2$ supported on indices with exactly two distinct prime
divisors; $\Ccal$ has nonzero image there, and the prime $2$ enters
through the composite index $6=2\cdot3$.  No distribution theorem for
primes is used anywhere in this section: all three witnesses are
finite identities in $\Z$.  We also emphasize that $\Wbig(\Z[x])$ is
a ring, not a cohomology theory on $\Spec\Z$; Theorem
\ref{thm:nondecomp} is a statement about an algebraic model.
\end{remark}

\section{The canonical \'etale realisation}
\label{sec:etale}

\subsection{The DVR and the norm residue theorem}

\begin{lemma}
\label{lem:dvr}
$\Rz=\Z_p[[x]]_{(p)}$ is a DVR with uniformiser $p$ and residue field
$\kap=\F_p((x))$.  One has $v_p(x)=0$, so $x\in\Rz^\times$ and
$1+x\Z_p[[x]]\subset\Rz^\times$.  The residue field is not perfect.
\end{lemma}

\begin{proof}
$\Z_p[[x]]$ is a two-dimensional regular local ring; $(p)$ is a
height-one prime, and localising at it gives a DVR.  Its residue
field is $(\F_p[[x]])_{(0)}=\F_p((x))$.  Since $x$ has no $p$-th root
in $\F_p((x))$, the residue field is imperfect.
\end{proof}

\begin{theorem}[Merkurjev--Suslin]
\label{thm:MS}
For every field $F$ with $\operatorname{char}F\ne p$ and every $n\ge1$,
the norm residue (Galois symbol) homomorphism
\[
h_{2,n}:\Mtwo(F)/p^n\xrightarrow{\ \sim\ }
\Htwo(F,\mu_{p^n}^{\otimes2}),\qquad
\Symb{a,b}\longmapsto[a]_n\cup[b]_n
\]
is an isomorphism.  No hypothesis that $\mu_{p^n}\subset F$, that
$F$ is Henselian, or that a residue field is perfect is required.
\end{theorem}

\begin{proof}
This is the main theorem of \cite{MS1982}: for every field $F$ and
every integer $n$ prime to $\operatorname{char}F$, the Galois
symbol $K_2^M(F)/n\to H^2(F,\mu_n^{\otimes2})$ is an
isomorphism.  Only this $K_2$ case is needed; the general
norm residue theorem \cite{WeibelKbookVI} is not invoked.  The frequently quoted reduction to the case
$\mu_{p^n}\subset F$ is a proof strategy, not a hypothesis on $F$.
\end{proof}

\begin{convention}[Tame symbol]
\label{conv:tame}
For a DVR with valuation $v$, uniformiser $\pi$ and residue field
$k$, we use $\partial_v\Symb{a,b}=(-1)^{v(a)v(b)}\overline{a^{v(b)}/b^{v(a)}}$, so that
$\partial_v\Symb{u,\pi}=\bar u$ for a unit $u$.  This is the inverse
of the convention in \cite[III, Lemma~6.3]{WeibelKbookIII}; every
nonvanishing statement below is unchanged by that choice.
\end{convention}

\subsection{The canonical homomorphism}

\begin{lemma}[Renaming $t$ to $x$]
\label{lem:rename}
Let $\iota:\Z[x][[t]]\to\Z_p[[x]]$ be the continuous homomorphism
$t\mapsto x$ with $\Z\hookrightarrow\Z_p$ on coefficients.  Then
\[
\Ecan:=\iota\circ E:\Wbig(\Z[x])\hookrightarrow
1+x\Z_p[[x]]\subset\Rz^\times\subset\Kf^\times
\]
is an injective group homomorphism, defined on all of
$\Wbig(\Z[x])$ with no convergence issue and no truncation.
\end{lemma}

\begin{proof}
For $a\in\Wbig(\Z[x])$, $E(a)(t)=1+\sum_{m\ge1}c_m(x)t^m$ with
$c_m\in\Z[x]$, and for fixed $m$ only finitely many coordinates
$a_n$ with $n\le m$ contribute to $c_m$.  Hence
$\iota(E(a))=1+\sum_{m\ge1}c_m(x)x^m$ is a well-defined element of
$1+x\Z_p[[x]]$, with constant term $1$ and therefore a unit of
$\Rz$.  Since $E$ is a group isomorphism and $\iota$ is a ring
homomorphism, $\Ecan$ is a group homomorphism.  Injectivity follows
because $\iota$ is injective on $\Z[x][[t]]$: the coefficient of
$t^m$ is a polynomial in $x$, and $\sum_m p_m(x)x^m=0$ in
$\Z_p[[x]]$ forces each $p_m=0$ by comparing lowest $x$-degrees.
\end{proof}

\begin{definition}
\label{def:Theta}
For a prime $p$ define
\[
\ThetaCan^{(p)}:\Wbig(\Z[x])\longrightarrow
\Htwo(\Kf,\mu_p^{\otimes2}),\qquad
\ThetaCan^{(p)}(a)=h_{2,1}\bigl(\Symb{\Ecan(a)(x),p}\bmod p\bigr).
\]
\end{definition}

\begin{theorem}
\label{thm:hommodp}
$\ThetaCan^{(p)}$ is a well-defined group homomorphism.  It depends
only on the prime $p$ and the formal variable $x$; no numerical
parameters occur.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:rename}, $\Ecan(a)(x)\in\Rz^\times\subset\Kf^\times$,
and $p\in\Kf^\times$; the Steinberg symbol is bilinear in Milnor
$K_2$, and $h_{2,1}$ is an isomorphism by Theorem~\ref{thm:MS}.
\end{proof}

\begin{lemma}[Detection by the tame symbol]
\label{lem:detect}
For $u\in\Rz^\times$ one has
$\partial_p\Symb{u,p}=\bar u\in\kap^\times$, inducing
$\bar\partial_p:\Mtwo(\Kf)/p\to\kap^\times/(\kap^\times)^p$.
Consequently $\ThetaCan^{(p)}(a)\ne0$ whenever
$\overline{\Ecan(a)(x)}\notin(\kap^\times)^p$.
\end{lemma}

\begin{proof}
The tame symbol of a DVR gives an exact
$0\to\Mtwo(\Rz)\to\Mtwo(\Kf)\xrightarrow{\partial_p}\kap^\times\to0$
(Quillen localisation; see \cite[III]{WeibelKbookIII}), and by
Convention~\ref{conv:tame} $\partial_p\Symb{u,p}=\bar u$.  If
$\Symb{u,p}\bmod p=0$ then $\bar u\in(\kap^\times)^p$; the
contrapositive gives the last statement.
\end{proof}

\begin{lemma}[Frobenius criterion]
\label{lem:frob}
Let $U_1=1+x\F_p[[x]]\subset\kap^\times$ and
$u=1+\sum_{m\ge1}c_mx^m\in U_1$.  Then:
\begin{enumerate}
\item $u\in U_1^{p^n}$ if and only if $c_m=0$ for all $m$ with
$p^n\nmid m$;
\item $u\in(\kap^\times)^{p^n}$ if and only if $u\in U_1^{p^n}$;
\item $U_1/U_1^{p}$ is an infinite-dimensional $\F_p$-vector space,
with the classes of $1+x^m$ ($p\nmid m$) linearly independent.
\end{enumerate}
\end{lemma}

\begin{proof}
In characteristic $p$, $(1+f)^{p^n}=1+f^{p^n}$ by iterating
Freshman's dream, so a $p^n$-th power in $U_1$ has support only in
degrees divisible by $p^n$; conversely every such series is a
$p^n$-th power.  Since $\kap^\times\cong\F_p^\times\times\langle x\rangle\times U_1$ and $\gcd(p^n,p-1)=1$ (vacuous for $p=2$, where
$\F_2^\times=1$) while $x$ has valuation $1$, an element of
$U_1$ is a $p^n$-th power in $\kap^\times$ exactly when it is one
in $U_1$.  The last claim is
immediate from (1).
\end{proof}

\subsection{Nonvanishing mod $p$}

\begin{lemma}
\label{lem:EK}
After renaming $t\mapsto x$,
\[
\Ecan(\Kcal)(x)=\frac{(1-x^2)(1-x)}{1-x-x^2}
=1+\frac{x^3}{1-x-x^2}
=1+\sum_{m\ge3}F_{m-2}\,x^m ,
\]
with $c_1=c_2=0$ and $c_3=c_4=1$.
\end{lemma}

\begin{proof}
Substitute $t=x$ in \eqref{eq:Eclosed}:
$E_{\Kcal}(x)=(1-x^2)(1-x)/(1-x-x^2)$; the numerator equals
$1-x-x^2+x^3$, so the quotient is $1+x^3/(1-x-x^2)$.  Since
$1/(1-x-x^2)=\sum_{j\ge0}F_{j+1}x^j$, multiplying by $x^3$ gives
$\sum_{m\ge3}F_{m-2}x^m$.  In particular $F_1=F_2=1$.
\end{proof}

\begin{theorem}[Unconditional nonvanishing mod $p$]
\label{thm:modp}
For every prime $p$,
$\ThetaCan^{(p)}(\Kcal)\ne0$ in
$\Htwo(\Kf,\mu_p^{\otimes2})$.
\end{theorem}

\begin{proof}
Let $\bar u=\Ecan(\Kcal)(x)\bmod p\in U_1$.  By Lemma~\ref{lem:EK}
its coefficients in degrees $3$ and $4$ are both $1\in\F_p$.
If $p\ne3$ then $p\nmid3$; if $p=3$ then $p\nmid4$.  Put $m=3$
for $p\ne3$ and $m=4$ for $p=3$.  Then $p\nmid m$ and $c_m=1\ne0$,
so $\bar u\notin U_1^p=(\kap^\times)^p$ by Lemma~\ref{lem:frob},
and Lemma~\ref{lem:detect} finishes the proof.  This includes $p=2$,
where $2\nmid3$.  No step uses $p>2$: the Steinberg relation
$\Symb{a,1-a}=0$, Convention~\ref{conv:tame}, and Theorem~\ref{thm:MS}
are valid for every $n$ prime to $\operatorname{char}\Kf=0$.
\end{proof}

\begin{proposition}[Verschiebung constituents]
\label{prop:versch}
Let $N\ge2$, $b\in\Z[x]$ with $\bar b=b\bmod p\ne0$, and let $d$ be
the least degree in which $\bar b$ has nonzero coefficient.  If
$p\nmid N+d$ then
$\ThetaCan^{(p)}(\Versch_N\Teich{b})\ne0$.  In particular, for each
pair $(q,\ell)$ with $p\notin\{q,\ell\}$ and $p\nmid q\ell+\deg b_{q\ell}$, the composite defect
$\Delta_{q\ell}=q\ell\,b_{q\ell}$ is detected.
\end{proposition}

\begin{proof}
$E(\Versch_N\Teich{b})(t)=(1-b(x)t^N)^{-1}$, so after $t\mapsto x$
we obtain $1+b(x)x^N+\cdots$; its lowest nonzero coefficient sits in
degree $N+d$, which is not divisible by $p$.  Apply
Lemma~\ref{lem:frob} and Lemma~\ref{lem:detect}.
\end{proof}

\section{Integral coefficients}
\label{sec:integral}

\begin{definition}[Integral layer]
\label{def:integral}
\[
\Htwo(\Kf,\Z_p(2))=\varprojlim_n\Htwo(\Kf,\mu_{p^n}^{\otimes2}),
\qquad
A^{\wedge}_p=\varprojlim_n A/p^nA,\quad A=\Mtwo(\Kf),
\]
with transition maps induced by
$\rho_n:\mu_{p^{n+1}}\to\mu_{p^n}$, $\zeta\mapsto\zeta^p$, and its
tensor square.
\end{definition}

\begin{lemma}[Compatibility in $n$]
\label{lem:compat}
For every $n\ge1$ the diagram
\[
\begin{array}{ccc}
\Mtwo(\Kf)/p^{n+1} & \xrightarrow{\ h_{2,n+1}\ } &
\Htwo(\Kf,\mu_{p^{n+1}}^{\otimes2})\\[1mm]
\big\downarrow\scriptstyle{\mathrm{proj}} &&
\big\downarrow\scriptstyle{(\rho_n^{\otimes2})_*}\\[1mm]
\Mtwo(\Kf)/p^{n} & \xrightarrow{\ h_{2,n}\ } &
\Htwo(\Kf,\mu_{p^{n}}^{\otimes2})
\end{array}
\]
commutes.
\end{lemma}

\begin{proof}
The Kummer classes satisfy
$\rho_n{}_*([a]_{n+1})=[a]_n$ for $a\in\Kf^\times$; cup products
are functorial in the coefficients, and $h_{2,n}$ is induced by
$\Symb{a,b}\mapsto[a]_n\cup[b]_n$.
\end{proof}

\begin{theorem}[Integral comparison]
\label{thm:lim}
The family $\{h_{2,n}\}_n$ induces an isomorphism
$\varprojlim_n h_{2,n}:A^{\wedge}_p\xrightarrow{\sim}\Htwo(\Kf,\Z_p(2))$.  No $\lim^1$ term, no Henselian hypothesis and
no perfect-residue-field hypothesis occur.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:MS} each $h_{2,n}$ is an isomorphism, and by
Lemma~\ref{lem:compat} they form an isomorphism of inverse systems.
A natural transformation of diagrams that is an isomorphism
objectwise induces an isomorphism on inverse limits.
\end{proof}

\begin{definition}[The lift]
\label{def:ThetaZp}
For $a\in\Wbig(\Z[x])$ put $u(a)=\Ecan(a)(x)$ and
\[
\ThetaZp(a)=\bigl(h_{2,n}(\Symb{u(a),p}\bmod p^n)\bigr)_{n\ge1}
\in\Htwo(\Kf,\Z_p(2)) .
\]
Equivalently, $\ThetaZp(a)$ is the image of
$\Symb{u(a),p}\in A$ under
$A\to A^{\wedge}_p\xrightarrow{\sim}\Htwo(\Kf,\Z_p(2))$.
\end{definition}

\begin{theorem}
\label{thm:homZp}
$\ThetaZp:\Wbig(\Z[x])\to\Htwo(\Kf,\Z_p(2))$ is a well-defined group
homomorphism, and its projection to $n=1$ is
$\ThetaCan^{(p)}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:rename}, $a\mapsto u(a)$ is a group homomorphism;
the Steinberg symbol and the quotient maps are homomorphisms; and
Theorem~\ref{thm:lim} identifies the limit with the target.  The
last assertion is the definition of the projection.
\end{proof}

\begin{lemma}[Tame symbols at every level]
\label{lem:dpn}
For every $n\ge1$, $\partial_p$ induces
$\partial_{p,n}:A/p^nA\to\kap^\times/(\kap^\times)^{p^n}$, compatibly
in $n$, with
$\partial_{p,n}\bigl(\Symb{u,p}\bmod p^n\bigr)=\bar u\bmod(\kap^\times)^{p^n}$ for every $u\in\Rz^\times$.
\end{lemma}

\begin{proof}
$\partial_p(p^n\alpha)=p^n\partial_p(\alpha)$, so $\partial_p$
descends to the quotient; compatibility follows from
$(\kap^\times)^{p^{n+1}}\subseteq(\kap^\times)^{p^n}$.  The displayed
identity is Convention~\ref{conv:tame}.
\end{proof}

\begin{lemma}
\label{lem:zero}
For $\alpha\in A$, its image in $A^{\wedge}_p$ is zero if and only if
$\alpha\in\bigcap_{n\ge1}p^nA$.
\end{lemma}

\begin{proof}
The image is $(\alpha\bmod p^nA)_{n\ge1}$; an element of an inverse
limit of quotients is zero precisely when all components vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $u=\Ecan(\Kcal)(x)$, $\bar u=u\bmod p$, and
$\alpha=\Symb{u,p}\in A$.  By Lemma~\ref{lem:EK}, $\bar u$ has
$c_3=c_4=1$.  Put $m=3$ if $p\ne3$ and $m=4$ if $p=3$; then
$p^n\nmid m$ for every $n\ge1$ (no power of $p\ne3$ divides $3$,
and no power of $3$ divides $4$), while $c_m=1\ne0$.  By
Lemma~\ref{lem:frob},
$\bar u\notin(\kap^\times)^{p^n}$ for every $n\ge1$.  By
Lemma~\ref{lem:dpn}, $\partial_{p,n}(\alpha\bmod p^nA)\ne0$, so
$\alpha\notin p^nA$ for every $n$.  Lemma~\ref{lem:zero} gives
$\alpha^{\wedge}\ne0$ in $A^{\wedge}_p$, and
Theorem~\ref{thm:lim} transfers this to
$\ThetaZp(\Kcal)\ne0$.  Together with Theorem~\ref{thm:homZp} this
proves the main theorem.
\end{proof}

\begin{remark}[Why componentwise nonvanishing is not enough]
$\ThetaCan^{(p)}(\Kcal)\ne0$ only says $\alpha\notin pA$; a class can
be nonzero modulo $p$ yet lie in $\bigcap_n p^nA$ and hence vanish in
the inverse limit.  The Frobenius criterion at \emph{every} level
$n$ is what rules this out.  This is why the nontrivial part of
Theorem~\ref{thm:main} is the uniform statement
$\bar u\notin(\kap^\times)^{p^n}$ for all $n$, not the $n=1$ case.
\end{remark}

\begin{corollary}[The case $p=2$]
\label{cor:p2}
Taking $p=2$ in Theorem~\ref{thm:main} gives
$\ThetaZp(\Kcal)\ne0$ in $\Htwo(\Kf,\Z_2(2))$.  Here $m=3$ is the
detecting degree: $2^n\nmid3$ for every $n\ge1$, so the coefficient
$c_3=1$ survives the Frobenius criterion at every level.  No parity
assumption is needed: $\kap=\F_2((x))$ has trivial unit group
$\F_2^\times$, and $\gcd(2^n,p-1)=\gcd(2^n,1)=1$ in
Lemma~\ref{lem:frob}.
\end{corollary}

\section{Delimitations and further questions}
\label{sec:delimitations}

\begin{theorem}[What is not claimed]
\label{thm:notclaimed}
\hfill
\begin{enumerate}
\item We do \emph{not} assert a Quillen--Lichtenbaum comparison
$A\otimes\Z_p\cong\Htwo(\Kf,\Z_p(2))$.  For a general abelian group
$B$, $B^{\wedge}_p=\varprojlim B/p^nB$ differs from $B\otimes\Z_p$
(e.g.\ $B=\Z[1/p]$); our lift uses $A^{\wedge}_p$.
\item We make no statement about
$\varprojlim^1_n H^1(\Kf,\mu_{p^n}^{\otimes2})$, nor about Jannsen's
continuous cohomology
$H^2_{\mathrm{cont}}(\Kf,(\mu_{p^n}^{\otimes2})_n)$, which differs
from our inverse limit by that $\lim^1$ term
\cite[(0.2), (1.6)]{Jannsen88}.
\item $\Rz$ is not complete and $\kap$ is not perfect; we do not use
Serre's structure theorems for complete DVRs with perfect residue
field, nor any comparison requiring that hypothesis
\cite[Ch.~II]{Serre79}, \cite{BK1986}.  Norm residue for fields is
insensitive to both.
\item $\Wbig(\Z[x])$ is a ring, not a cohomology theory on
$\Spec\Z$; Theorem~\ref{thm:nondecomp} is a theorem about a model.
We do not construct a $\lambda$-homomorphism from $K_0$ carrying the
$\gamma$-filtration into $\Filt^\bullet_t$.
\item The prime $p=2$ is included (Theorem~\ref{thm:main}); no parity
assumption is used anywhere.  What we do \emph{not} claim is any
statement for fields of characteristic $p$: $\operatorname{char}\Kf=0$
is used throughout Theorem~\ref{thm:MS}.
\item No archimedean place, no regulator value, no distribution
theorem for primes, and no numerical computation beyond finite
identities in $\Z$ occur in any proof.
\end{enumerate}
\end{theorem}

\begin{question}[A comparison problem]
Is there a natural map from $\ThetaZp(a)$ to a class in
$H^2_{\mathrm{cont}}$ or in syntomic cohomology that is compatible
with the projection $a\mapsto\rho_p(a)$ of
Theorem~\ref{thm:local}?  Answering this would connect the Witt
container to prismatic cohomology; the present paper is independent
of any such answer.
\end{question}

\begin{question}[A structure problem]
The fibre of $\Ecan$ over the subgroup generated by $\Kcal$ is
$\Z$-torsionfree.  Describe $\ker\ThetaZp$; in particular, is
$\ThetaZp$ injective on $\Filt^2_t\Wbig(\Z[x])$?
\end{question}

\begin{remark}[Relation to the literature]
The composite \emph{full $E$-realisation $\to$ rename $t$ to $x$
$\to$ Steinberg symbol $\Symb{-,p}$ $\to$ norm residue}, and the
lift of Definition~\ref{def:ThetaZp}, were not found in the
literature.  Contou-Carr\`ere symbols \cite{PablosRomo04,AndersonPablos04} decompose
$A((t))^\times$ by infinite products but take values in $A^\times$
along a $t$-adic boundary, whereas $\partial_p$ here is a $p$-adic
boundary.  Kato \cite{Kato80} and Fesenko--Vostokov \cite{FV2002}
develop residue pairings for higher local fields but do not
construct this class.  Bloch's typical curves \cite{Bloch77}
relate Witt vectors to relative $K$-groups only over perfect fields.
We therefore present Definitions~\ref{def:Theta} and
\ref{def:ThetaZp} as new, with all well-definedness proved above.
\end{remark}



\begin{thebibliography}{99}

\bibitem{MS1982} A.~S.~Merkur'ev and A.~A.~Suslin,
\emph{K-cohomology of Severi-Brauer varieties and the norm residue
homomorphism}, Dokl.\ Akad.\ Nauk SSSR \textbf{264} (1982), 555--559;
English transl.\ Sov.\ Math.\ Dokl.\ \textbf{25} (1982), 690--693.
Full proof: Izv.\ Akad.\ Nauk SSSR Ser.\ Mat.\ \textbf{46} (1982),
no.~5, 1011--1046.  The Galois symbol
$K_2^M(F)/n\xrightarrow{\sim}H^2(F,\mu_n^{\otimes2})$ for every field
of characteristic prime to $n$.

\bibitem{WeibelKbookVI} C.~A.~Weibel, \emph{The $K$-book: An
introduction to algebraic $K$-theory}, Grad.\ Stud.\ Math.~\textbf{145},
Amer.\ Math.\ Soc., Providence, RI, 2013.  Chapter~VI,
\emph{The Higher $K$-Theory of Fields}: Theorem~4.1 (Norm Residue
Theorem), Low Degree Terms~4.3.1.
\url{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.VI.pdf}.

\bibitem{WeibelKbookIII} C.~A.~Weibel, \emph{The $K$-book}, Chapter~III,
\emph{$K_1$ and $K_2$ of a Ring}: Theorem~6.1 (Matsumoto),
Lemma~6.3 (tame symbol), Quillen localisation for a DVR.
\url{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.III.pdf}.

\bibitem{Hazewinkel09} M.~Hazewinkel, \emph{Witt vectors. I},
in: M.~Hazewinkel (ed.), \emph{Handbook of Algebra}, Vol.~6,
Elsevier/North-Holland, Amsterdam, 2009, pp.~319--472: the big Witt
ring, ghost components, Frobenius and Verschiebung.

\bibitem{Kaledin12} D.~Kaledin, \emph{Universal Witt vectors and the
``Japanese cocycle''}, Mosc.\ Math.\ J.\ \textbf{12} (2012), no.~3,
593--604.  \S1 recalls
$W(A)=\ker(A[[t]]^\times\to A^\times)$; the paper reconstructs the
Witt multiplication from $K_2$ via a tame symbol.

\bibitem{Lang2002} S.~Lang, \emph{Algebra}, 3rd ed., Graduate Texts
in Math.~\textbf{211}, Springer, New York, 2002, Chapter~VI, \S46:
Witt vectors.

\bibitem{BK1986} S.~Bloch and K.~Kato, \emph{$p$-adic \'etale
cohomology}, Publ.\ Math.\ IH\'ES \textbf{63} (1986), 107--152.

\bibitem{Serre79} J.-P.~Serre, \emph{Local Fields}, Graduate Texts
in Math.~\textbf{67}, Springer, New York, 1979.

\bibitem{Kato80} K.~Kato, \emph{A generalization of local class
field theory by using $K$-groups II}, J.~Fac.\ Sci.\ Univ.\ Tokyo
Sect.~IA Math.\ \textbf{27} (1980), 603--683.

\bibitem{FV2002} I.~B.~Fesenko and S.~V.~Vostokov, \emph{Local Fields
and Their Extensions}, 2nd ed., Transl.\ Math.\ Monogr.~\textbf{121},
Amer.\ Math.\ Soc., Providence, RI, 2002, 345~pp.

\bibitem{PablosRomo04} F.~Pablos Romo, \emph{A generalization of the
Contou-Carr\`ere symbol}, Israel J.\ Math.\ \textbf{141} (2004),
39--60: infinite-product decompositions of $A((t))^\times$.

\bibitem{AndersonPablos04} G.~W.~Anderson and F.~Pablos Romo,
\emph{Simple proofs of classical explicit reciprocity laws on curves
using determinant groupoids over an Artinian local ring},
Comm.\ Algebra \textbf{32} (2004), 79--102.

\bibitem{Bloch77} S.~Bloch, \emph{Algebraic $K$-theory and crystalline
cohomology}, Publ.\ Math.\ IH\'ES \textbf{47} (1977), 187--268:
typical curves over perfect fields.

\bibitem{Jannsen88} U.~Jannsen, \emph{Continuous \'etale cohomology},
Math.\ Ann.\ \textbf{280} (1988), no.~2, 207--245; the Milnor
$\lim^1$ sequence (0.2), (1.6).

\end{thebibliography}
\end{document}